\documentclass[11pt,a4paper]{amsart}
\usepackage{etoolbox}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,amssymb,mathtools,xcolor}
\usepackage[margin=30mm,top=29mm,bottom=27mm,headheight=15pt]{geometry}
\definecolor{ink}{RGB}{22,66,94}
\usepackage[pdfcreator={},colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\pdfsuppressptexinfo=15\fi
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}

\DeclareMathOperator{\Tr}{Tr}\DeclareMathOperator{\CT}{CT}
\title[Symmetries of extremal conformal field theories]{Finite Symmetry Groups of\\ Extremal Conformal Field Theories}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{}
\AtBeginEnvironment{tabular}{\small\setlength{\tabcolsep}{4pt}}
\ifdefined{/Producer()}\fi
\hypersetup{pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={},pdfcreator={},pdfproducer={}}
\begin{document}
\begin{abstract}
We bound traces on the first energy level above the extremal threshold under explicit cyclic orbifold hypotheses. At central charge $24k$, each fixed order $N>1$ gives a normalized trace of size $O_N(k^{-2})$, uniformly in the anomaly. At $12k$ with one supersymmetry the bound is $O_{N,\Lambda}(k^{-1})$ for involutions and odd orders under a threshold bound. Positive Fourier coefficients at primitive twisted cusps allow induction over divisors of the order. Three-cycle characters then give $n=O(\sqrt k/\log k)$ for alternating symmetries in both families. An anomalous bosonic involution requires even $k$ and has trace at most $D_k^{1/2+o(1)}$ in absolute value. Using the companion twist-gap theorem for non-anomalous involutions, both involution phases have exponentially small normalized traces in $\sqrt k$. For orbifold chains from lattice theories to extremal targets at $c=48$ we also show that the product of the group orders must be divisible by six under exact commuting-pair covariance. For an order-three lattice step at rank 48 we prove divisibility by three of the new threshold dimension using a mixed current moment.
\end{abstract}
\maketitle

\section{Introduction}

An extremal conformal field theory at $c=24k$ is a holomorphic vertex operator algebra whose only primary field of weight at most $k$ is the identity. With $q=e^{2\pi i\tau}$, its partition function is determined by the expansion
\begin{equation}\label{Z}
Z_k=q^{-k}\prod_{n\ge2}\frac1{1-q^n}+O(q).
\end{equation}
Such theories were introduced by Höhn \cite{Hoh} and proposed by Witten \cite{Wit} as duals of pure three-dimensional gravity. There is an $\mathcal{N}=1$ version at $c=12k$, with no superprimary fields of weight below $k/2$ other than the identity. With $x=e^{\pi i\tau}$ its Neveu--Schwarz partition function is
\[
F_k=x^{-k}\prod_{n\ge2}\frac{1+x^{2n-1}}{1-x^{2n}}+s+O(x),
\]
where $s\ge0$ is the number of superprimaries of weight $k/2$. The coefficients of $x,x^2,\dots$ do not depend on $s$. 

The known examples have very large sporadic symmetry groups, and it is natural to ask which groups could act on extremal theories in general. Gaiotto \cite{Gai} showed that the Monster cannot act at $c=48$, and \cite{Hon} excludes the Baby Monster from the $\mathcal{N}=1$ theory at $c=72$ for $0\le s\le5374$ under the hypotheses there. Here we prove constraints valid for all $k$ and all groups.

Throughout, group actions satisfy the hypotheses of Section~\ref{setup} for each element. Let $W_k$ be the weight space of weight $k+1$ in the bosonic case and $(k+1)/2$ in the $\mathcal{N}=1$ case, and $D_k=\dim W_k$. One has $\log D_k\sim B\sqrt k$ with
\begin{equation}\label{B}
B=\tfrac{10\pi}{\sqrt6}=12.82\ldots\ \text{(bosonic)},\qquad B=\tfrac{3\pi}{\sqrt2}=6.66\ldots\ (\mathcal{N}=1).
\end{equation}

\begin{theorem}\label{trace}
For every $N\ge2$ there is a constant $C_N$ such that
\[
|\Tr(g|W_k)|\le C_N\,\frac{D_k}{k^2}
\]
for every $k\ge1$, every extremal theory at $c=24k$, and every automorphism $g$ of order~$N$ that satisfies the hypotheses of Section~\ref{setup}.
\end{theorem}

No assumption is made on the anomaly of $g$. In the $\mathcal{N}=1$ case write $V_k(x)=\prod_{n\ge2}\frac{1+x^{2n-1}}{1-x^{2n}}$ and let $S_k$ be the coefficient of $x^k$ in $\theta_3(x)^4V_k(x)$. This is the natural size of $s$; for odd $k$ one automatically has $s\le3S_k$ (Remark~\ref{srem}).

\begin{theorem}\label{susytrace}
Let $N$ be $2$ or an odd integer at least $3$, and $\Lambda>0$. There is a constant $C_{N,\Lambda}$ such that
\[
|\Tr(g|W_k)|\le C_{N,\Lambda}\,\frac{D_k}{k}
\]
for every extremal $\mathcal{N}=1$ theory at $c=12k$ with $s\le\Lambda S_k$ and every automorphism $g$ of order $N$ that fixes the $\mathcal{N}=1$ vector and satisfies the hypotheses of Section~\ref{setup}.
\end{theorem}

\begin{corollary}\label{equi}
Let $G$ be a fixed finite group acting faithfully on an extremal theory at $c=24k$. Then the multiplicity of every irreducible character $\chi$ of $G$ in $W_k$ is
\[
\frac{\chi(1)}{|G|}D_k\bigl(1+O_G(k^{-2})\bigr).
\]
In particular every irreducible representation of $G$ occurs in $W_k$ when $k\ge k_0(G)$. The same holds for $\mathcal{N}=1$ theories with error $O_{G,\Lambda}(k^{-1})$ under the same threshold bound if every nontrivial element of $G$ has order $2$ or odd order.
\end{corollary}

For a \emph{fixed} theory with symmetry group $G$, the states of high energy are distributed as in the regular representation \cite{PS}. Corollary~\ref{equi} concerns instead the lowest nontrivial level, and is uniform over all theories of the given central charge.

\begin{theorem}\label{alt}
Suppose the alternating group $A_n$ acts nontrivially on a theory as in Theorem~\ref{trace} or \ref{susytrace}. As $k\to\infty$,
\[
n\le(4B+o(1))\frac{\sqrt k}{\log k},\qquad \log|A_n|\le(2B+o(1))\sqrt k.
\]
\end{theorem}

\begin{theorem}\label{simple}
There are constants $C$ and $k_0$ (depending on $\Lambda$ in the $\mathcal{N}=1$ case) such that every nonabelian finite simple group $G$ acting nontrivially on such a theory with $k\ge k_0$ acts faithfully on $W_k$ and satisfies $|G|\le e^{Ck}$.
\end{theorem}

\begin{remark}
These results do not exclude any fixed group for large $k$. On the contrary, a large multiple of the regular representation satisfies all trace bounds. They bound the size of a symmetry group in terms of the central charge.
\end{remark}

A second question concerns construction by orbifolds. Gemünden and Keller constructed cyclic and non-abelian orbifolds of extremal lattices in ranks 48 and 72 and computed their low-weight spectra \cite{GK,GKnon}. We ask which threshold dimensions can occur along a sequence of orbifolds. Under exact covariance of commuting-pair traces, Theorem~\ref{chain} and its odd-order refinement show that a chain from a lattice theory to an extremal theory at $c=48$ must have product of orders divisible by six. Theorem~\ref{latthree} rules out a first step of order three followed solely by steps of order prime to three, even for lattices with roots. The question for general mixed sequences remains open.

\section{Setup}\label{setup}

\subsection*{Hypotheses}
Let $V$ be the vertex operator (super)algebra of the theory and $g$ an automorphism of order $N$. Put $\Gamma_g=\langle g\rangle$ in the bosonic case and $\Gamma_g=\langle g,\sigma\rangle$ in the $\mathcal{N}=1$ case, where $\sigma$ is the parity. We assume that $V$ and $\mathcal{A}=V^{\Gamma_g}$ are simple, of CFT type and strongly rational; that the modules of $\mathcal{A}$ form a modular tensor category of global dimension $|\Gamma_g|^2$ with positive quantum dimensions, whose $S$-matrix gives the transformation of characters; and that the irreducible $\mathcal{A}$-modules are unitary. For $\mathcal{N}=1$ and $g$ of order $2$ we assume the same for $g\otimes g$ on $V\otimes V$. When we speak of a group $G$ of symmetries, we assume this for all its elements.

We specify the structural inputs separately from regularity results \cite{CM,McR,DNR}. Assume holomorphicity (self-duality in the NS sense for superalgebras), spin-statistics, positive lowest weights off the vacuum, and the bosonic cyclic data below. In the super case assume the simultaneous eigenspaces are distinct simple currents with the indicated charge law. Assume induction identifies the monodromy sectors with the corresponding twisted spaces, with free orbits occurring once, compatibly for powers. We require positive-energy unitary Virasoro or NS actions on the sectors counted below and the Ramond bound $G_0^2=E\ge0$ in every parity-twisted sector used, including products with powers of $g$. Unitarity of the even subalgebra alone would not imply self-adjointness of this odd mode. Assume these inputs for every cyclic subgroup used, with $g$ fixing the supercurrent in the NS case.

Put $E=L_0-k$ in the bosonic case and $E=L_0-k/2$ for $\mathcal{N}=1$. We write $e(u)=e^{2\pi iu}$.

\subsection{Twisted sectors, bosonic case}
The fusion ring and the modular data of $\mathcal{A}=V^{\langle g\rangle}$ are described in \cite{EMS}. All irreducible modules are simple currents. They can be labelled $X_{a,r}$ with $a\in\Z$, $r\in\Z/N$, so that $X_{0,r}$ is the $e(r/N)$-eigenspace of $g$ on $V$ and $L_0\equiv\frac{ar}N+\frac{\kappa a^2}{N^2}\pmod1$ on $X_{a,r}$, for an integer $\kappa$ modulo $N$ that depends on $g$, the anomaly. The direct sum $T_{g^a}=\bigoplus_rX_{a,r}$ is the $g^a$-twisted sector. For $a,b\in\Z$ put
\begin{equation}\label{Fab}
F_{(a,b)}=e\Bigl(\frac{\kappa ab}{N^2}\Bigr)\sum_{r}e\Bigl(\frac{br}N\Bigr)\Tr_{X_{a,r}}q^{E}.
\end{equation}
Then $F_{(0,b)}=\Tr_V(g^bq^E)$, and the coefficients of $F_{(a,b)}$ are bounded in absolute value by the dimensions of the $L_0$-eigenspaces of $T_{g^a}$.

\begin{lemma}\label{transf}
One has $F_{(a,b)}(\gamma\tau)=F_{(a,b)\gamma}(\tau)$ for $\gamma\in SL_2(\Z)$, and
\[
F_{(a+Nu,b+Nv)}=e\Bigl(\frac{\kappa(av-bu)}N\Bigr)F_{(a,b)}\qquad(u,v\in\Z).
\]
In particular $F_g:=F_{(0,1)}$ satisfies $F_g(\gamma\tau)=e\bigl(-\frac{\kappa c}{N^2}\bigr)F_g(\tau)$ for $\gamma\in\Gamma_1(N)$ with lower left entry $c$.
\end{lemma}
\begin{proof}
For $T$ the first statement follows from the weights. For $S$ it follows from $S_{(a,r),(a',r')}=\frac1Ne\bigl(-\frac{ar'+a'r}N-\frac{2\kappa aa'}{N^2}\bigr)$. The second follows from $X_{a+N,r}=X_{a,r+2\kappa}$. For the last one apply it to $(0,1)\gamma=(c,d)$ with $c\equiv0$, $d\equiv1\pmod N$. Indeed the sum over $r$ selects $a'=b$ modulo $N$. With this lift the remaining phase is $e(-\kappa ab/N^2-ar'/N)$, including the normalization in \eqref{Fab}.
\end{proof}

\subsection{Superconformal sectors}
Use $\Gamma_\theta=\langle S,T^2\rangle$ and suppose first that the order $N$ is odd. Write $\mathcal{J}=\langle u\rangle\times\langle f\rangle$ for the even charge-one and odd invariant currents. Their mutual monodromies are trivial, so $\mathcal{J}$ equals its centralizer by the global dimension assumption. In each monodromy fiber the sum of squared dimensions is $2N$, by Fourier inversion of orthogonality of the current rows of $S$.
For $X$ in the fiber with $M(u,X)=e(1/N)$ and $M(f,X)=1$, a stabilizer $u^r f^p$ must have $(-1)^p e(r/N)=1$ by balancing. Thus its orbit has size $2N$, and every member has dimension one. As $X^N$ centralizes $\mathcal{J}$, replacing $X$ by $fX$ if necessary gives $X^N=u^j$. Hence $\theta_X^{N^2}=1$. Write $\theta_X=e(\kappa/N^2)$. Then $M(X^N,X)=\theta_X^{2N}$ gives $j=2\kappa\bmod N$.
In \eqref{Fab} use the pair $X^a u^r\oplus fX^a u^r$. These pairs exhaust the NS fibers by dimension. The sum of the two $S$ rows kills nontrivial $f$ monodromy and doubles the other coefficients to the bosonic normalization. Under $T^2$ the parity and central charge signs disappear. This proves Lemma~\ref{transf} on $\Gamma_\theta$. The other cusp charts have representatives $\gamma TS$ up to translation, $\gamma\in\Gamma_\theta$. The parity insertion selects Ramond fibers under $S$, so the characters are bounded by the assumed energy condition.

\begin{lemma}\label{sector}
Let $N=2$ in the $\mathcal{N}=1$ case. There are $\delta\in\{0,\frac18,\dots,\frac78\}$, $\mu\in\{1,\sqrt2\}$ and a direct sum $T_g$ of irreducible $\mathcal{A}$-modules not isomorphic to $\mathcal{A}$, such that $F_g(-1/\tau)=\mu\Tr_{T_g}q^E$ and $2E\in\delta+\Z$ on $T_g$. Moreover $F_g(1-1/\tau)$ is bounded as $\tau\to i\infty$.
\end{lemma}
\begin{proof}
The four eigenspaces of $\langle g,\sigma\rangle$ on $V$ form a group $\mathcal{J}$ of simple currents of $\mathcal{A}$ with trivial mutual monodromies, which is its own centralizer. Label $j\in\mathcal{J}$ by its eigenvalue $r$ under $g$ and its parity $p$; its twist is $p$. Let $\mathcal{S}$ be the set of irreducible modules whose monodromy with every $j$ is $r(j)$. By the same row orthogonality $\sum_{X\in\mathcal{S}}d_X^2=4$, $\mathcal{J}$ permutes $\mathcal{S}$ transitively, and $F_g(-1/\tau)=\sum_{X\in\mathcal{S}}d_X\Tr_Xq^E$. If $jX\cong X$, comparison of twists gives $pr=1$. So the stabilizer of $X$ is contained in $\{1,(-,-)\}$ and $d_X=\mu\in\{1,\sqrt2\}$. For transitivity, $X^*Y$ for any two members centralizes $\mathcal{J}$, hence decomposes into currents in $\mathcal{J}$. Reciprocity then gives $Y=jX$.

If $\mu=1$, then $X^2\in\mathcal{J}$ and $\theta_X^4=\theta_{X^2}=\pm1$, so $L_0\in\frac18\Z$ on $X$. If $\mu=\sqrt2$, consider $g\otimes g$ on $V\otimes V$. Its twisted character is the square of that of $g$ and has coefficients in $2\Z$. They are rational, so the constant $\mu$ of $g\otimes g$ is $1$, and the sums of two weights of $T_g$ lie in $\frac18\Z$. In both cases $L_0\in\frac1{16}\Z$. Tensoring with $\mathcal{J}$ changes weights by elements of $\frac12\Z$. For the last claim $T$ inserts parity up to the central sign, so $S$ selects the parity-twisted fiber with the required energy bound. The NS descendant count on the unweighted sum also follows by pairing constituents under the invariant odd current $f$ of sign $(-,+)$. Its action on this fiber is free by the stabilizer test. Each pair induces to the extension by $f$, which contains the supercurrent.
\end{proof}

\section{Positive Eisenstein series}

Fix $N\ge2$ and $\kappa\in\Z/N$. For $n$ prime to $N$ let $\bar n$ be an inverse of $n$ modulo $N$. Define
\begin{equation}\label{Eis}
\mathcal{E}(\tau)=\sum_{\substack{m,n\in\Z\\(n,N)=1}}e\Bigl(-\frac{\kappa\bar nm}N\Bigr)\frac1{(Nm\tau+n)^2}\;-\;\epsilon_\kappa\frac{\varphi(N)}{N^2}\,G_2(\tau),\qquad G_2=\frac{\pi^2}3E_2,
\end{equation}
where $\epsilon_\kappa=1$ if $N|\kappa$ and $\epsilon_\kappa=0$ otherwise, and the sum is taken over $n$ first. Denote the NS version for odd $N$ by $\mathcal{E}^\theta$. To obtain it, restrict both sums to pairs of opposite parity, with coordinates $(Nm,n)$ in the first sum and the ordinary lattice coordinates in the second. Here $G_2$ denotes the horizontal-first sum over all nonzero pairs before restriction. Use $d=1,2$ respectively, $z=e(\tau/d)$, and the group $\Gamma_1(N)$ intersected in the second case with $\Gamma_\theta$. Write $\sigma(t)$ for the divisor sum, zero off the positive integers.

\begin{proposition}\label{eis}
The kernel has weight two with inverse multiplier to $F_g$. At NS or bosonic charts with bottom row $(a+Nu,Nv)$ and $(a,N)=1$ its weight-two slash is
\[
-e(-\kappa av/N)\sum_{M\ge0}\rho_a(M)z^M,\qquad \ell=N^2M\equiv-d\kappa a^2\pmod N .
\]
Every coefficient $\rho_a$ on this progression is positive. Here $a$ is a fixed integer lift. At arbitrary charts Fourier coefficients are $O_N(1+\sigma(dN^2M))$ on the grid of denominator $dN^2$. At Ramond cusps the constant vanishes.
\end{proposition}
\begin{proof}
For the modular law relabel $(Nm',n')=(Nm,n)\gamma$. On the stated subgroup, $n'\equiv n$ and $m'\equiv m+nc/N$ modulo $N$, giving $e(\kappa c/N^2)$. To justify relabeling insert $(\Im\tau)^s|Nm\tau+n|^{-2s}$ and continue to zero. For periodic weights split the lattice into cosets modulo $dN^2$. Horizontal Poisson summation has exponentially decaying nonzero modes. Its zero mode on each nonzero row is proportional to
\[
 \int_{\mathbb R}(u+i)^{-2}(1+u^2)^{-s}du=-s\sqrt\pi\,\Gamma(s+1/2)/\Gamma(s+2).
\]
Summing the rescaled rows gives a simple pole from the mean weight only (split into arithmetic progressions). Thus the correction to horizontal summation is universal times the lattice mean. Averaging in $m$ kills it for nonzero anomaly, and otherwise the means cancel by the prefactor in \eqref{Eis}, also with the parity restriction by coprimality. At any chart the horizontal zero row gives a finite constant and the positive coefficients are bounded by a fixed multiple of the sum of frequency factors over factorizations on the indicated grid. At Ramond charts the zero row would require both original coordinates odd or both even, so it is absent.
Put $H_d(t,N)=\sum_{nR=t,(n,N)=1}\epsilon_d(n,R)R$ over positive factors. The sign is positive except when $d=2$, $n$ even and $R$ odd. For nonzero anomaly one obtains
\[
 \rho_a(M)=\frac{8\pi^2}{d^2N^3}H_d(\ell,N).
\]
For zero anomaly $\rho_a(0)=\pi^2\varphi(N)/((d+2)N^2)$ and for $M>0$,
\[
 \rho_a(M)=\frac{8\pi^2}{d^2N^2}\left(H_d(\ell/N,N)-{\bf1}_{N^2\mid\ell}\varphi(N)H_d(\ell/N^2,1)\right).
\]
An inactive term is omitted. Indeed at $S$ sum $(n\tau-Nm)^{-2}$ first over $m$, with the phase in \eqref{Eis}. For $n>0$ the horizontal step is $dN$, so the frequencies are $R/(dN^2)$ with $nR\equiv-d\kappa\bmod N$. This follows by splitting $m$ into progressions modulo $dN$ and using $\sum_j(w+j)^{-2}=-4\pi^2\sum_{r>0}r e(rw)$ in the upper half-plane. The parity shift contributes $(-1)^R$ exactly for even $n$ in the NS case. The finite geometric sum contributes $N$ and negative rows double the result. At zero anomaly cancel a factor $N$ in $R$ and subtract the full kernel, whose horizontal constant is $\pi^2/(d+2)$.
More generally write $(s,Nt)=(Nm,n)\gamma$. Then $n\equiv a^{-1}s$ and $m=sv-tc$, so $\bar n m\equiv av-a^2t/s$ modulo $N$. This proves both the phase and the substituted anomaly. The parity restriction is invariant here.
The factor of $H_2$ at $2^j$ is $2^{j+1}-3$ for $j\ge1$ and one for $j=0$. Other unrestricted factors are ordinary divisor sums. In the subtracted case write $M=m_N m'$ integral with $m_N$ supported on primes of $N$ and $(m',N)=1$. The bracket factors as
\[
 H_d(m',1)\bigl(Nm_N-\varphi(N)\sigma(m_N)\bigr)>0
\]
by the finite geometric sums. This also proves a linear lower bound on integers prime to $N$. Without subtraction $H_d(t,N)\ge t/2$ by the same local factors.
\end{proof}

For involutions in the $\mathcal{N}=1$ case we use theta constants instead. Let $U=\theta_4^4/\theta_3^4$ and $y=16\theta_3^4/\theta_2^4=x^{-1}+8+\cdots$.

\begin{proposition}\label{thetaker}
In the situation of Lemma~\ref{sector} put $K^\infty=K=\theta_3^4$ if $\delta=0$, and $K^\infty=\theta_3^{4\delta}\theta_4^{4(1-\delta)}$, $K=\theta_3^{4\delta}\theta_2^{4(1-\delta)}$ if $0<\delta<1$. Then
\[
\CT(F_gK^\infty)=\CT\bigl(F_g(-1/\tau)K\bigr),\qquad\CT(F_g\,yK^\infty)=\CT\bigl(F_g(-1/\tau)\cdot16U^{-1}K\bigr),
\]
and $K$ and $U^{-1}K$ have nonnegative coefficients.
\end{proposition}
\begin{proof}
We use the residue theorem on $X(2)$, whose cusps $\infty,0,1$ have width $2$. Take branches positive on the imaginary axis. The two parabolic loops at infinity and zero generate the group modulo sign, so their cancelling multipliers suffice. Under $\tau\mapsto-1/\tau$ one has $\theta_3^4\mapsto-\tau^2\theta_3^4$, $\theta_4^4\mapsto-\tau^2\theta_2^4$ and $y\mapsto16/U$. The multipliers of $F_g$ and $K^\infty$ at the cusp $0$ are $e(\delta)$ and $e(-\delta)$. At the cusp $1$, $K^\infty$ and $yK^\infty$ vanish and $F_g$ is bounded. For positivity note that $4(1-\delta)\in\frac12\Z$ and $\theta_2\theta_3=\frac12\theta_2(\tau/2)^2$. So $(\theta_2\theta_3)^{1/2}$, and hence $\theta_3^{4\delta}\theta_2^{4(1-\delta)}$, has nonnegative coefficients. Also $U^{-1}=\prod_{n\ge1}\bigl(\frac{1+x^{2n-1}}{1-x^{2n-1}}\bigr)^8$.
\end{proof}

\section{There are no light twist fields}

Write $M=-E$ in the bosonic case and $M=-2E$ for $\mathcal{N}=1$. Let $d(i)$ be the coefficients of $\prod_{n\ge1}(1-q^n)^{-1}$, respectively of $\prod_{n\ge1}\frac{1+x^{2n-1}}{1-x^{2n}}$. By hypothesis all weights in a twisted sector $T_h$, $h\ne1$, are positive. For $h'>0$ and $c>1$ the Virasoro Verma module of weight $h'$ is irreducible, and for $c>\frac32$ so is the NS Verma module. So the dimension of the eigenspace of $T_h$ with given $M\ge0$ is $\sum_{i\ge0}d(i)\Pi_h(M+i)$, where $\Pi_h(M)\in\Z_{\ge0}$ is the number of (super)primaries, and $\Pi_h(M)=0$ for $M\ge k$.

Put $b=\frac{2\pi}{\sqrt6}$ in the bosonic case and $b=\frac\pi{\sqrt2}$ for $\mathcal{N}=1$. By the Hardy--Ramanujan formula and its analogue, $d(i)\asymp(1+i)^{-1}e^{b\sqrt i}$. With $B$ as in \eqref{B},
\[
B^2=b^2+(4\pi)^2\ \text{(bosonic)},\qquad B^2=b^2+(2\pi)^2\ (\mathcal{N}=1),
\]
so $B=5b$ and $B=3b$ respectively. Put
\[
Q_k=k^{-1/2}e^{b\sqrt k}.
\]

\begin{lemma}\label{conv}
Let $M\to\infty$, and let $i$ run over the integers with $0\le i\le M$.
\begin{enumerate}
\item $\sum_id(i)\,\bigl(1+\sigma(N^2(M-i))\bigr)\ll_N e^{b\sqrt M}$ for $M\in N^{-2}\Z$, and the same sum restricted to any fixed residue class of $i$ modulo $N$, with $\sigma(N^2(M-i))$ replaced by $M-i$, is $\gg_N e^{b\sqrt M}$.
\item $\sum_id(i)\,(1+M-i)^{1/4}e^{\sqrt{(B^2-b^2)(M-i)}}\ll e^{B\sqrt M}$.
\item $D_k\asymp k^{-1/2}e^{B\sqrt k}$.
\item If $v_i$ is the number of states of weight $i$ in the vacuum module, respectively of weight $i/2$, then $v_k+\sum_{n=1}^kv_{k-n}\,\sigma(n)\ll Q_k$.
\end{enumerate}
\end{lemma}
\begin{proof}
Here are details of the coefficient estimates, with $z=q$ or $x$. Write $P(z)=\sum d(i)z^i$. The vacuum product is $(1-z)P(z)$ in both cases. For $w=t-iu$, $|u|\le t^{7/5}$, eta inversion gives
\[
 P(e^{-w})\sim C w^{1/2}\exp(b^2/(4w)),\qquad C>0.
\]
Indeed in the NS case use $\prod_{j\ {\rm odd}}(1+z^j)=\prod_{j\ {\rm odd}}(1-z^{2j})/(1-z^j)$ and express odd products by dividing full products by their even parts. For the circle outside this arc, the first logarithmic harmonic of the reciprocal product gives a loss at least
\[
 \sum_{j\ge1}e^{-ajt}(1-\cos(aju))\gg t^{-1}\min(1,\operatorname{dist}(au,2\pi\Z)^2/t^2),
\]
where $a=1,2$ respectively, by geometric summation. All numerator factors have modulus at most their radial value. Near $\pi$ in the second case, within $t^{7/5}$, the odd factors with $1\le jt\le2$ each lose a fixed ratio. Thus outside the main arc the relative loss is exponential in at least $t^{-1/5}$.
At $t=b/(2\sqrt i)$ expand $iw+b^2/(4w)$ with $i$ here the integer index. The linear term cancels and the real loss is comparable to $u^2/t^3$. On the scale $u=t^{3/2}v$ the limiting Gaussian has a positive integral. The factors $t^{1/2}$ and $t^{3/2}$ give $d(i)\asymp i^{-1}e^{b\sqrt i}$, and insertion of $1-z$ gives $v_i\asymp i^{-3/2}e^{b\sqrt i}$.
For (1), when $M-i=O(\sqrt M)$ we have
\[
d(i)\asymp M^{-1}e^{b\sqrt M}e^{-b(M-i)/2\sqrt M},
\]
and $\sum_{1\le j\le J}\sigma(j)\le J^2$ by summing divisors. For $i\ge M/2$ the displayed estimate remains an upper bound by concavity. Sum in blocks of length $\sqrt M$ with exponentially decaying weights. The remaining range loses exponentially in $\sqrt M$. A single block with $\sqrt M\le M-i\le2\sqrt M$ proves the lower bound in any fixed progression. This argument also gives (4), using $v_i$, and works for any fixed denominator.
For (2) set $A=\sqrt{B^2-b^2}$. The maximum of $b\sqrt i+A\sqrt{M-i}$ is $B\sqrt M$ at $i=b^2M/B^2$. Its loss is comparable to the squared displacement divided by $M^{3/2}$ on a fixed interior neighborhood, and at least a constant times $\sqrt M$ outside. The powers sum to $-1+1/4+3/4=0$.
For (3) use $H= j(\tau)-744$ or $H=16/((1-U)U)-24$ respectively. The latter is invariant under $S,T^2$, is bounded at cusp one and has expansion $x^{-1}+O(x)$. Both have only a simple pole at infinity. Define $P_n(H(w))$ by the generating series
\[
 -\frac{zH'(z)}{H(z)-H(w)}=1+\sum_{n\ge1}P_n(H(w))z^n .
\]
Here the arguments denote local parameters. Factoring $H(z)-H(w)=(z^{-1}-w^{-1})(1+O(zw))$ and taking a logarithmic derivative gives $P_n(H(w))=w^{-n}+O(w)$. More explicitly, if $H(z)=z^{-1}+\sum_{j\ge1}h_jz^j$, the ratio after removing $z^{-1}-w^{-1}$ is $1-w\sum_{j\ge1}h_jz^j+O(w^2)$. Its negative logarithmic derivative with respect to $\log z$ contributes $w\sum_{j\ge1}jh_jz^j$ to first order. Thus
\[
 D_k=\sum_{n=1}^k v_{k-n}\,n[z^n]H(z).
\]
The matching of principal parts leaves only a constant by compactness, since the NS character is bounded at the other cusp. Inversion at zero gives $H(e^{-w})\sim\exp(A^2/(4w))$ on the preceding main arc. Outside it modular reduction bounds the pole contribution by the exponential of $A^2/(4t)$ times a factor in the exponent at most $1/4$ for denominators at least two, or $t^2/(t^2+u^2)$ at the origin. Indeed the transformed height at $r/s$ is $\Im\tau/|s\tau-r|^2$ and the remaining compact part is bounded. In the period-two case the odd integers lead to the bounded cusp. The same Gaussian calculation gives $[z^n]H\sim C' n^{-3/4}e^{A\sqrt n}$ with $C'>0$. Applying the interior maximum calculation with $v_{k-n}$ proves (3), including its lower bound.
\end{proof}

\begin{proposition}\label{light}
In the situation of Theorem~\ref{trace} or \ref{susytrace}, for every $h\ne1$ in $\langle g\rangle$,
\[
\sum_{0\le M<k}\Pi_h(M)\,e^{b\sqrt M}\le C\,Q_k,
\]
where $C$ depends only on $N$ (and on $\Lambda$).
\end{proposition}
\begin{proof}
Consider first the bosonic case, and argue by induction on the order $N$ of $h$. We apply the residue theorem on $X_1(N)$ to $F_h\mathcal{E}\,d\tau$, where $\mathcal{E}$ is defined with the anomaly $\kappa$ of $h$. The cusps are given by the bottom rows $(a,b)$ modulo $N$, and there $F_h$ becomes $F_{(a,b)}$ up to a phase. Identify primitive rows modulo simultaneous sign and right translations $(a,b)\mapsto(a,b+ja)$. Weight each constant term by the positive cusp width, omitting a common factor. In the NS subgroup use even translations at NS charts, which still allow $b=0$ for unit $a$ since $N$ is odd.

\emph{Cusps with $(a,N)=1$.} We may take $b\equiv0$. By Proposition~\ref{eis} the contribution to the sum of residues is a negative multiple of $\sum_M\rho_a(M)\dim T_{h^a}(M)$, where $T_{h^a}(M)$ is the eigenspace with $E=-M$; the phase $\zeta=e(-\kappa av/N)$ in the chart of Proposition~\ref{eis} is cancelled by that of $F_h$. The unsigned sum equals $\sum_M\Pi_{h^a}(M)\Psi_a(M)$ with $\Psi_a(M)=\sum_id(i)\rho_a(M-i)$. By Proposition~\ref{eis}, $\Psi_a(M)>0$ for all admissible $M\ge0$, and $\rho_a(M)\gg_N M$ for $M$ in a fixed residue class modulo $N$ (use the local factors if $N\nmid\kappa$, or if $M\notin\Z$; and $M\in\Z$ prime to $N$ otherwise). So $\Psi_a(M)\gg_N e^{b\sqrt M}$ by Lemma~\ref{conv}(1).

\emph{Cusps with $N|a$.} There $F_h$ becomes $\Tr_V(h^bq^E)$, whose polar part consists of vacuum descendants, fixed by $h$. By Proposition~\ref{eis} and Lemma~\ref{conv}(4) the contribution is $O_N(Q_k)$.

\emph{Other cusps.} Here $h^a\ne1$ has order less than $N$. The coefficients of $F_{(a,b)}$ are bounded by $\dim T_{h^a}(M)$, and those of $\mathcal{E}$ by Proposition~\ref{eis}. By Lemma~\ref{conv}(1) the contribution is $\ll_N\sum_M\Pi_{h^a}(M)e^{b\sqrt M}\ll_N Q_k$ by induction.

Since the residues add up to zero, the first type of contribution is $O_N(Q_k)$, which proves the claim for $h$ (and all $h^a$ with $(a,N)=1$).

For odd orders in the NS family the argument is the same with $\mathcal{E}^\theta$ on $\Gamma_\theta\cap\Gamma_1(N)$. At the Ramond cusps $\mathcal{E}^\theta$ vanishes and $F_h$ is bounded, so they do not contribute. The constant term of $\Tr_V(h^bq^E)$ is at most $v_k+s$, and $s\le\Lambda S_k\ll \Lambda Q_k$ by Lemma~\ref{conv}(4). For NS order two we use the first identity of Proposition~\ref{thetaker}. For $K^\infty$ a coefficientwise absolute majorant is $\theta_3^4$ for integral powers. For half-integral powers use $\theta_3^3\theta_4(2\tau)$ with absolute values bounded by $\theta_3^3\theta_3(2\tau)$, since $\theta_3\theta_4=\theta_4(2\tau)^2$. These majorants have partial sums $O((1+J)^2)$ by counting lattice points, sufficient for the block estimate. On the twisted side $K(e^{-t})\asymp t^{-2}$ by theta inversion, with nonnegative coefficients on one shifted integer grid. The tail beyond $L/t$ is at most $e^{-L/2}K(e^{-t/2})$, so for fixed large $L$ the partial sum through $L/t$ is $\gg t^{-2}$. Taking $t=M^{-1/2}$ and using the estimate for $d(i)$ gives the required lower bound. For bounded admissible $M$ the initial term of $K$ suffices.
\end{proof}

Since $\Pi_h(M)$ is an integer, the proposition says that $T_h$ has no primary fields with $e^{b\sqrt M}>CQ_k$. In other words, \emph{every twist field has weight at least of order $\sqrt k\log k$}. A lighter one would have too many descendants of zero energy.

\section{Proof of the trace bounds}

\begin{proof}[Proof of Theorems~\ref{trace} and \ref{susytrace}]
Work on the subgroup of Section 3 for bosons or odd NS order. Choose a weight-two form $\Omega$ of inverse multiplier with sole polar part $z^{-1}$ at infinity, vanishing at Ramond cusps in the NS case. To construct it pass to the compact curve for the kernel of the finite multiplier. Prescribe the differential $z^{-1}d\tau$ in principal part at infinity and its equivariant translates above that cusp. The stabilizer acts trivially on this prescription by the period. Every principal residue is zero, so the Mittag-Leffler theorem for differentials applies. Average with the character to project to the required eigenspace. Elsewhere a regular differential gives a vanishing constant term. Choose once for each of finitely many types.
In a cusp chart put $\tau=u+iw$. Reduction to finitely many standard charts gives a bound $O_N(w^{-2})$ away from poles for $w<1$. At a rational pole $r/s$ it gives at most a constant times
\[
 w^{-2}\exp\left(\frac{2\pi}{d}\frac{w}{s^2((u-r/s)^2+w^2)}\right).
\]
This uses the weight-two slash factor and the single allowed pole. In an untwisted chart the relative lower-left entry is divisible by $N$, by multiplying the two chart matrices modulo $N$. Thus all finite pole denominators there are at least $N$. Elsewhere only denominator one can attain the largest rate. Within distance $w$ of such a pole the integral is
\[
 \ll_N w^{-2}e^{2\pi/(dw)}\int_{-w}^w e^{-c u^2/w^3}du\ll_N w^{-1/2}e^{2\pi/(dw)} .
\]
Outside these intervals the exponent is at most half as large. Integrate over a full period of the kernel subgroup, multiplying by $e^{2\pi Mw/d}$. Taking $w=M^{-1/2}$ gives $O_N((1+M)^{1/4}e^{A\sqrt M})$, $A=4\pi/d$. In untwisted charts take $w=1/(N\sqrt M)$ to get $O_{N,\epsilon}(e^{(A/N+\epsilon)\sqrt M})$. Constants and small indices are harmless.

Normalizing by the width at infinity, the residue theorem for $F_g\Omega\,d\tau$ gives
\[
\Tr(g|W_k)+L_g=-\sum(\text{contributions of the cusps with }N\nmid a),
\]
where $L_g$ comes from the polar and constant terms of $\Tr_V(g^bq^E)$. We have $|L_g|\le e^{(B'+o(1))\sqrt k}$ with $B'^2=b^2+(A/N)^2<B^2$. So $L_g$ is smaller than $D_k$ by an exponential factor in $\sqrt k$. This follows by maximizing the convolution exponent as in Section 4, including the possible NS constant of size $O_\Lambda(Q_k)$. By Lemma~\ref{conv}(2) the right side is at most
\begin{equation}\label{rhs}
C_N\sum_{1\ne h\in\langle g\rangle}\sum_M\Pi_h(M)\,e^{B\sqrt M}\le C_N\sum_h\Bigl(\sum_M\Pi_h(M)e^{b\sqrt M}\Bigr)\max_{\Pi_h(M)\ne0}e^{(B-b)\sqrt M}.
\end{equation}
By Proposition~\ref{light} the sum in parentheses is $O_N(Q_k)$, and $\Pi_h(M)\ne0$ implies $e^{b\sqrt M}\ll_N Q_k$. So \eqref{rhs} is
\[
\ll_N Q_k^{1+(B-b)/b}=Q_k^{B/b}=k^{-B/2b}e^{B\sqrt k}\ll k^{\frac12-\frac B{2b}}D_k .
\]
As $B/b=5$, the exponent is $-2$.

In the NS case $B/b=3$, giving exponent $-1$. For NS order two use the second identity of Proposition~\ref{thetaker} in place of $\Omega$. The kernel $yK^\infty$ has precisely the required leading term, vanishes at cusp one and has no pole at zero. The same chart estimate applies with group $\Gamma(2)$, since all its cusp multipliers have finite order. Its transform at zero is $-16U^{-1}K$.
\end{proof}

\begin{remark}\label{srem}
The generating series in Section 4 evaluated at the NS cusp one has $H(w)=-24$. The logarithmic derivative is $2\theta_4^4-\theta_3^4$ by $x\,d(1-U)/dx=(1-U)U\theta_3^4$ (the modular lambda derivative). Thus the value of $F_k$ there is $s+[x^k](2\theta_4^4-\theta_3^4)V_k$. This cusp value equals $(-1)^k$ times a nonnegative Ramond count. For odd $k$ this implies $s\le3S_k$ by absolute majorization.
\end{remark}
\subsection{Anomalous bosonic involutions}

\begin{proposition}
Every bosonic involution is non-anomalous for odd $k$. In the anomalous case $|\Tr(g|W_k)|\le D_k^{1/2+o(1)}$.
\end{proposition}
\begin{proof}
Write $\vartheta(q)=\sum_{j\in\mathbb Z}q^{j^2}$. Use $K_0=\theta_4(2\tau)^4$ on $\Gamma_0(2)$. It is periodic and its weight-two slash at $S$ is $-\theta_2(\tau/2)^4/4$. Translation by two there negates it, cancelling the anomalous multiplier. These parabolics generate the group modulo sign. The anomalous residue identity requires $R_k\ge0$ since the width-two twisted kernel is $\theta_2(\tau/2)^4/2$ with nonnegative coefficients. Its partial sums on the shifted grid grow quadratically by the radial argument of Section 4. Its first power $q^{1/4}$ covers the first admissible index. Thus the weighted primary sum of Proposition~\ref{light} is $O(R_k)$. Its untwined-side coefficient is
\[
R_k=[q^k]A(q),\qquad
A(q)=(1-q)\prod_{m\ge1}(1-q^m)^{-1}\vartheta(-q)^4 .
\]
By Jacobi's triple product,
\[
A(-q)=(1+q)\prod_{m\ {\rm even}}(1-q^m)^3
                   \prod_{m\ {\rm odd}}(1+q^m)^7
      =(1+q)\vartheta(q)^3\prod_{m\ {\rm odd}}(1+q^m).
\]
All products here run over positive integers. Every odd positive degree occurs already in the last product. In fact every even degree at least four is the sum of two distinct odd parts $1,k-1$, and degree two comes from the theta factors. Hence $(-1)^kR_k>0$ for every $k\ge0$. 

In the bosonic anomalous phase this identity gives $R_k\le\exp((b/2+o(1))\sqrt{k})$, with $b=2\pi/\sqrt6$. Indeed at $q=e^{-t}$ the theta factor grows polynomially and the logarithm of the odd product is $\pi^2/(24t)+O(1)$ by summation of $\log(1+e^{-u})$. Optimize the coefficient bound over $t$. Consequently every contributing primary satisfies $M\le k/4+o(k)$ by the lower estimate for $\Psi$ above. Thus its weight is at least $(3/4-o(1))k$. For the sharper trace estimate multiply $K_0$ by the invariant eta quotient $h=(\eta(\tau)/\eta(2\tau))^{24}$. This has leading term $q^{-1}$ and vanishes at zero. The twisted coefficient estimate just proved still applies, so the twisted contribution is $O(R_k^{B/b})$. On the untwisted side the error is $[q^k](1-q)P(q)hK_0$. Since $h=q^{-1}\prod_{j\ {\rm odd}}(1-q^j)^{24}$, an absolute majorant is
\[
 q^{-1}(1+q)\vartheta(q)^4\prod_{j\ {\rm odd}}(1+q^j)^{23}\prod_{j\ {\rm even}}(1-q^j)^{-1}.
\]
Its logarithm at $e^{-t}$ is $(23\pi^2/24+\pi^2/12)/t+O(\log(1/t))$. Optimization gives rate $2\sqrt{25\pi^2/24}=B/2$. Combining the two estimates proves the claim.
\end{proof}
\subsection{Exponential decay for order two}
\begin{corollary}
For a bosonic involution of trivial anomaly, assume the order-two simple-current extension correspondence of \cite[Section~2]{Seven}, including superlocality for half-integral weight. Then for either phase and any fixed
\[
 0<\delta\le 2b=4\pi/\sqrt6
\]
the absolute normalized trace on $W_k$ is $O_\delta(e^{-\delta\sqrt k})$.
\end{corollary}
\begin{proof}
In the anomalous case the preceding proposition gives rate $B/2$ for the normalized decay, larger than required. In the non-anomalous case the vacuum-block identity is proved in \cite[Proposition~4.1]{Seven}. Theorem~1.1 of \cite{Seven} gives $M=k-h\le k/4+(\pi/4)\sqrt k$. Only its analytic large-$k$ argument is needed here, independently of the finite recursion. In \eqref{rhs} use this bound in the maximum, keeping Proposition~\ref{light} for the sum. By concavity $\sqrt M\le\sqrt k/2+\pi/4$, so the resulting bound before normalization is
\[
 O\left(k^{-1/2}\exp\big(3b\sqrt k\big)\right).
\]
The untwisted rate $\sqrt{b^2+4\pi^2}=\sqrt7 b$ is strictly smaller, so the endpoint is included. Divide by $D_k$ and use $B=5b$. The proof in \cite{Seven} of the twist gap uses no trace estimate from this paper, so this application is independent of that paper's trace corollary.
\end{proof}
\section{Groups}

\begin{proof}[Proof of Corollary~\ref{equi}]
The multiplicity is $\frac1{|G|}\sum_g\overline{\chi(g)}\Tr(g|W_k)$. The term $g=1$ gives the main term, and the others are bounded by the theorems.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{alt}]
For $n\ge5$ simplicity gives an action faithful on the theory. By the order-three bound every three-cycle has normalized trace at most $C/k$ in either family. Induce to $S_n$. The dimension becomes $2D_k$, and the normalized trace at a three-cycle is the average of the two normalized traces under conjugation by even and odd representatives. Some irreducible constituent of shape $\lambda$ has normalized trace $r_\lambda\le C/k$ there, by dimension-weighted averaging. Three-cycle characters of $S_n$ are real. Let $c(u)$ and $h(u)$ be the content and hook length of a cell.

Set $J_i=\sum_{j<i}(j\,i)$. In $\sum_iJ_i^2$ the diagonal terms give $n(n-1)/2$ copies of the identity. The off-diagonal terms give each three-cycle once by choosing its largest moved letter as $i$. Using the content eigenvalues in the Young basis \cite{Mur} gives
\[
 \sum_{u\in\lambda} c(u)^2=n(n-1)/2+n(n-1)(n-2)r_\lambda/3 .
\]
The hook-square identity $\sum h(u)^2=n^2+\sum c(u)^2$ \cite{Men} and the arithmetic-geometric mean inequality imply
\[
 \frac1n\sum_{u\in\lambda}h(u)^2
 = n+\frac{n-1}{2}+\frac{(n-1)(n-2)}{3}r_\lambda
 \le \frac{3n}{2}+\frac{Cn^2}{3k}.
\]
The hook-length formula therefore yields the explicit inequality
\[
 2D_k\ge f^\lambda\ge
 \frac{n!}{(3n/2+Cn^2/(3k))^{n/2}} .
\]
Using $n!\ge(n/e)^n$ gives $\log(2D_k)\ge(n/2)\log\min(n,k)-O_C(n)$. In particular $n\ge k$ is impossible for large $k$. For $n<k$, this gives $n\log n\le(2B+o(1))\sqrt k$ on any subsequence with $n\to\infty$, first absorbing the linear error to get $n=o(\sqrt k)$. Inverting $n\log n$ proves the claim. Bounded $n$ is immediate. Finally $\log|A_n|\le n\log n$ gives the asserted order bound.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{simple}]
$G$ has even order. For large $k$ an involution acts nontrivially on $W_k$, by the trace bound. So $G$ acts faithfully on $W_k$, and the minimal degree $R(G)$ of a nontrivial complex representation satisfies $R(G)\le D_k\le e^{(B+1)\sqrt k}$. The sporadic groups are finite in number. For $G=A_n$, Theorem~\ref{alt} gives $\log|G|\le n\log n=O(\sqrt k)$. Let $G$ be of Lie type, of rank $r$ over a field with $q$ elements. By Landazuri and Seitz \cite{LS}, $\log R(G)\ge c\,r\log q$ with an absolute constant $c>0$, apart from finitely many groups, while $\log|G|\le Cr^2\log q$. So $r\log q=O(\sqrt k)$, hence $r=O(\sqrt k)$, and $\log|G|=O(k)$.
\end{proof}

\section{Examples}\label{small}

At $c=24$ take $p=2,3,5,7,13$, trivial anomaly and conjugate generators. The twining function is invariant under $\Gamma_0(p)$ by Lemma~\ref{transf}. Write $e_p=24/(p-1)$ and $h_p=(\eta(\tau)/\eta(p\tau))^{e_p}$. This is invariant by the eta quotient criterion, with simple pole at infinity and simple zero at zero. For clarity, the prime kernel is proportional to $pE_2(p\tau)-E_2(\tau)$ by splitting the lattice sum into rows with second coordinate divisible by $p$ and its complement. Its slash at zero is $E_2(\tau/p)/p-E_2(\tau)$. Thus the residue theorem gives
\[
 (p-1)c_0+24\sum_{j=1}^{p-1}\sigma(j)c_j=24,
\]
where $c_j$ counts twisted states of energy $-j/p$. Strict positivity of weights excludes $j\ge p$. Therefore only $c_1=0,1$ is possible and all $c_j$ with $j>1$ vanish. Matching both principal parts and the untwisted constant gives
\[
 F_g=h_p+e_p+c_1p^{e_p/2}/h_p .
\]
Indeed $h_p(-1/\tau)=p^{e_p/2}/h_p(\tau/p)$. The first trace is $e_p(e_p-3)/2+e_p{\bf1}_{p=2}+c_1p^{e_p/2}$.

\begin{center}
\begin{tabular}{lrrrrr}
\toprule
order $p$&$2$&$3$&$5$&$7$&$13$\\
\midrule
first value&$276$&$54$&$9$&$2$&$-1$\\
second value&$4372$&$783$&$134$&$51$&$12$\\
\bottomrule
\end{tabular}
\end{center}
The rows reproduce the Monster values for $pB$ and $pA$. The anomaly condition matters, as the anomalous order-three class $3C$ has trace zero. At $c=48$ Gaiotto \cite{Gai} excludes the Monster. The companion calculation \cite{Seven} treats this and eight further central charges by crossing and character constraints. Its odd-index determinant test reaches $k=10001$. The exponential estimate here uses only the analytic large-index bounds.
\section{Orbifold chains and the threshold dimension}
Here extremality is needed only at the target. Let $b(V)=\dim V_k$ at $c=24k$. Write $Z_V=\Tr_V q^{L_0-k}$. Assume both theories have scalar modular invariant characters with integral coefficients, holomorphic in the upper half-plane and meromorphic at the cusp. For a group $G$ of order $N$ assume the orbifold $U$ has the exact sum
\[
 N Z_U=\sum_{gh=hg}F_{g,h},\qquad F_{1,1}=Z_V,
\]
over ordered pairs. Assume all summands are holomorphic on the upper half-plane with Laurent expansions in a common fractional power of $q$ over cyclotomic integers, with finite polar parts. Assume exact covariance
\[
 F_{g,h}(\gamma\tau)=F_{g^a h^c,g^b h^d}(\tau),\qquad
 \gamma=\begin{pmatrix}a&b\\c&d\end{pmatrix}\in SL_2(\Z).
\]
This is the usual normalization for type-zero cyclic orbifolds with compatible lifts. For noncyclic groups these are explicit additional hypotheses. Projective covariance alone does not suffice.

\begin{theorem}\label{chain}
Under these assumptions
\[
 N b(U)\equiv b(V)\pmod 3\quad(3\nmid N),\qquad
 N b(U)\equiv b(V)\pmod 4\quad(2\nmid N).
\]
\end{theorem}
\begin{proof}
First, $Z_V$ and $Z_U$ belong to $\Z[j]$ by cancellation of principal parts. For either character its constant term is congruent modulo 24 to its value at either elliptic point. Indeed $j(i)=1728$ and $j(\rho)=0$ for $\rho=e^{2\pi i/3}$. For $r>0$ use $E_4\equiv1$ modulo 24 to obtain
\[
 \CT j^r\equiv [q^r]\prod_{m\ge1}(1-q^m)^{-24r}\pmod{24}.
\]
Writing $a_n$ for the coefficients of this product, logarithmic differentiation gives $ra_r=24r\sum_{j=1}^r\sigma_1(j)a_{r-j}$, as required.

Second, every summand evaluated at either point is an algebraic integer. Form the monic polynomial with all the summands as roots, retaining repetitions. Its coefficients are scalar modular functions by permutation covariance. Period one removes fractional exponents, and the coefficients of the remaining Fourier series are algebraic integers. Cancelling the principal parts with powers of $j$ and then evaluating the constant remainder shows that the polynomial has coefficients in the ring of algebraic integers adjoined with $j$. Specialization and transitivity of integrality prove the assertion.

At $\rho$, $R=(ST)^2$ sends $(g,h)$ to $(g^{-1}h,g^{-1})$. Its fixed pairs have $h=g^{-1}$ and $g^3=1$. When $3\nmid N$ the identity pair is the only one. All other orbits have size three and each orbit contributes three equal values. Thus $(NZ_U(\rho)-Z_V(\rho))/3$ is both rational and an algebraic integer. At $i$, $S$ sends $(g,h)$ to $(h,g^{-1})$. Its square inverts both entries, so at odd order every nonidentity orbit has size four. The same argument with divisor four finishes the proof.
\end{proof}

\subsection{The factor of eight for odd orders}
For odd $N$ one can strengthen the second congruence to $Nb(U)\equiv b(V)\pmod8$. Thus the modulus is 24 when $\gcd(N,6)=1$. To prove this, for each nontrivial abelian subgroup generated by two commuting elements choose one nontrivial character of that subgroup. For a pair $(g,h)$ generating the subgroup, write the two character values as $e(a/N),e(b/N)$ and set
\[
 E_{g,h}(\tau)=\frac{12}{(2\pi i)^2}\wp((a\tau+b)/N;\tau).
\]
Use the same character for every generating pair of that subgroup. The point never lies in the period lattice. As a modular change preserves the generated subgroup, the weight-two slash action permutes these functions exactly as it permutes the traces. For $0\le a<N$ put $u=e(b/N)q^{a/N}$. The Fourier expansion is
\[
 E_{g,h}=1+12\frac{u}{(1-u)^2}
 +12\sum_{m,d\ge1}d q^{md}(u^d+u^{-d}-2).
\]
For $a>0$ expand the fraction in positive powers of $u$. For $a=0$ the root $u\ne1$ has odd order, so $1-u$ is a unit at every prime above two. Thus $E_{g,h}\equiv1\bmod4$ over the algebraic integers localized at two. The sum of $E_{g,h}F_{g,h}$ over nonidentity pairs is a weight-two form with zero constant term. Inversion of both entries fixes each summand by covariance under $-I$ and is free on these pairs. Taking one representative per orbit therefore gives half the sum, still with zero constant. Reduction modulo four gives $(Nb(U)-b(V))/2\equiv0\bmod4$, as claimed. This proof uses the exact covariance specified above.
\subsection{Two entries for the lattice \texorpdfstring{$P_{48n}$}{P48n}}
For standard lifts without order doubling, Section~4.2 of both arXiv:1802.10581v1 and the journal article \cite{GK} lists the same two constants. Here $b(V)=1224$.
\begin{center}
\begin{tabular}{rcrrr}
\toprule
Order & Cycle type & Printed $b(U)$ & Required divisor & Recomputed $b(U)$\\
\midrule
10 & $2^{-6}10^6$ & 142 & 3 & 144\\
21 & $1^4 3^{-4}7^{-4}21^4$ & 246 & 8 & 264\\
\bottomrule
\end{tabular}
\end{center}
Both entries appear to be misprints. The congruences exclude the listed values but do not determine their replacements. We compute the last column separately under the same covariance assumptions, using the order-two entry $648$ from the same table for the order-ten calculation.

Write $b_d$ for the orbifold constant of the subgroup of order $d$. For $n=pq$ with distinct primes, inclusion--exclusion on pairs gives
\[
 n b_n=p b_p+q b_q-b_1+C_n,
\]
where $C_n$ sums the constants for pairs generating the whole group. For a prime $p$ we have $p b_p=b_1+C_p$. In each fixed-point-free case here the generator trace is $f=\prod_{m\mid n}\eta(m\tau)^{-a_m}$ for cycle type $\prod m^{a_m}$, by the oscillator product. All generators have the same trace. For squarefree $n$,
\[
 C_n=\varphi(n)\sum_{d\mid n}(n/d)\CT(f|_0\gamma_d),
 \qquad \gamma_d=\begin{pmatrix}1&0\\d&1\end{pmatrix}.
\]
Indeed primitive pairs modulo $n$ up to unit scaling are the bottom rows of representatives for $\Gamma_0(n)\backslash SL_2(\Z)$. At denominator $d$ the translates of $\gamma_d$ have width $n/d$ and equal constants. By the eta transformation law the leading $q$-exponent there is
$-\sum_m a_m\gcd(d,m)^2/(24m)$, obtained by reducing $m/d$ to lowest terms. Positive exponents contribute nothing. At infinity the coefficient is
$a_1(a_1+1)/2+a_1+a_2$ by expansion through degree two, with absent exponents zero.

The powers of orders $p=3,5,7$ occurring here have types $1^{-t}p^t$ with $t=48/(p-1)$. Only infinity contributes, giving constants $252,54,20$ before multiplication by $p-1$, hence $b_3=576$, $b_5=288$, $b_7=192$. The fifth power at order ten has type $2^{24}$. Its lift is standard on its fixed lattice: the sign character there is invariant under the order-five restriction of the generator, whose difference from the identity has odd determinant (its characteristic polynomial is $\Phi_5^6$). Thus the sign character is trivial. We use $b_2=648$ as stated above.

For order ten only $d=5,10$ contribute. Both constants are $-6$ because $f=t_5(2\tau)$ with $t_5(z)=(\eta(z)/\eta(5z))^6$ invariant under $\Gamma_0(5)$, and $2/5$ is equivalent to infinity there. For order 21 only $d=1,21$ contribute. Both constants are $14$ by Fricke invariance, immediate from $\eta(-1/z)=\sqrt{-iz}\,\eta(z)$ and the symmetric exponents. Hence $C_{10}=4(2+1)(-6)=-72$ and $C_{21}=12(21+1)14=3696$. Substitution gives the last column. The script \texttt{check\_lattice\_rows.py} checks this arithmetic.

\subsection{The exceptional prime three}
For a type-zero cyclic orbifold of order three put $a=\dim(V_k)^g$, $b=b(V)$ and $t=\Tr(g|V_k)=(3a-b)/2$. Self-duality gives equal generator series. Write $B$ for the twisted constant, common to both sectors. With the lift fixed by $T$-covariance the integral-weight states are invariant, so $b(U)=a+2B$. In fact
\[
 B\equiv t\pmod{12},\qquad b(U)\equiv4a-b\pmod{24}.
\]
To see this, multiply $F_{1,g}$ by $3E_2(3\tau)-E_2(\tau)$ on $\Gamma_0(3)$. At infinity the latter starts at 2 and its higher coefficients are multiples of 24. Its weight-two transform at zero is $E_2(\tau/3)/3-E_2(\tau)$, with constant $-2/3$ and other coefficients in $8\Z$. The cusp widths are one and three. The sum of the two weighted constants vanishes by the residue theorem, giving $2t-2B\in24\Z$. Thus modulo three the new value is $a-b$. In particular, leaving residue zero at this step requires $3\nmid a$. Also $a\equiv b\bmod 2$ implies $b(U)\equiv3b\bmod8$. For orders five and seven the theorem directly gives $-b$ and $b$ modulo three, respectively.

\subsection{A necessary condition on the product of orders}
Let $M$ be the product of the group orders in a chain satisfying the hypotheses at every step. Multiplying the congruences transports the source residue to $M$ times the target residue whenever the corresponding prime does not divide $M$. For a positive-definite even unimodular lattice source, Borcherds \cite[Theorem 12.1]{Borch} proves $24\mid\CT(\theta_L/\Delta^k)$ in rank $24k>0$. This quotient is the lattice character since $\Delta=\eta^{24}$, so $24\mid b(V)$. See also \cite[Section 3.1]{LinPei}. At an extremal target $b=v_k=p(k)-p(k-1)$. Consequently
\[
 3\nmid v_k\ \Longrightarrow\ 3\mid M,\qquad
 8\nmid v_k\ \Longrightarrow\ 2\mid M .
\]
\begin{center}
\begin{tabular}{rrrrrrrrrrrr}
$k$&2&3&4&5&6&7&8&9&10&11&12\\
$v_k$&1&1&2&2&4&4&7&8&12&14&21\\
Required divisor of $M$&6&6&6&6&6&6&6&3&2&6&2\\
\end{tabular}
\end{center}
In particular a chain at $c=48$ using only orders $2,5,7,13$ cannot work in any order or length. One composite step could supply both primes. If all steps have prime order, an order-three step must first leave residue zero, and the fixed dimension there must be nonzero modulo three. These tests give necessary conditions only. The program \texttt{verify\_orbifold\_congruences.py} checks the finite examples and the orbit arithmetic.

\section{An order-three step from a rank-48 lattice}
In this section $c=48$. We assume the standard lattice twisted-module construction, the scalar Jacobi transformation law for integral semisimple currents used below, and a holomorphic type-zero orbifold with the normalizations of the preceding section. See \cite{KM,MS} for the Jacobi law and lattice conventions. We give the details since divisibility of the source constant alone does not justify division by three.

\begin{theorem}\label{latthree}
Let $V=V_L$ for an even positive-definite unimodular lattice of rank 48. Let $g$ be any order-three symmetry satisfying the type-zero and orbifold hypotheses above. Then
\[
 3\mid\dim(V_2)^g,\qquad 3\mid b(V/\!/\langle g\rangle).
\]
Here and below $V/\!/G$ denotes the holomorphic orbifold. The theorem includes inner shifts and does not require a rootless lattice.
\end{theorem}

\subsection{The current identity}
For a theory $W$ write $d_W=\dim W_1$. Let $u$ be a weight-one current with integral semisimple zero mode and Jacobi index $(u,u)/2$, with the form normalized by the current double pole. Then
\[
 12\Tr_{W_2}u_0^2=(u,u)\bigl(b(W)-24(d_W+3)\bigr).
\]
Indeed the second derivative in $2\pi iz$ of the trace with insertion $\exp(2\pi izu_0)$ at zero, minus $(u,u)E_2Z_W/12$, transforms with weight two. The anomalous terms cancel by the Jacobi exponential. The resulting differential has only the cusp as a possible pole and hence zero residue. The polar coefficients of $Z_W$ are $1,d_W$, giving the formula. Polarization gives the mixed identity on the lattice Cartan. In particular a current of norm prime to three forces $3\mid b(W)$.

\subsection{Reduction to large moving rank}
We explain why the lattice normal form does not restrict the automorphism. The reductive weight-one algebra has a $g$-stable Cartan subalgebra. Here is one proof. On the flag variety of its semisimple part, the action is the product of an inner automorphism and a diagram automorphism, allowing permutations of isomorphic factors. The inner part acts trivially on cohomology and the diagram action permutes the Schubert basis. Only even cohomology occurs and degree zero is fixed, so the Lefschetz number is positive. A stable Borel follows. Its Cartans form a torsor for its unipotent radical, with a compatible finite cyclic action. Such a torsor has a fixed point by successive passage to a central vector subgroup and its quotient. On a vector torsor one averages a finite orbit. Adjoin the center of the reductive algebra.

Inner conjugation takes this Cartan to the lattice Cartan and lifts by exponentials of weight-one zero modes. An automorphism preserving the lattice Cartan permutes its momentum spaces by an isometry of $L$. After dividing by a standard lift, it fixes the Cartan pointwise and acts by scalars on the irreducible Heisenberg Fock spaces. Products of momentum ground states make these scalars a character of the free lattice, hence a torus element. This proves the claimed reduction, including when the weight-one algebra is abelian.

Write $\nu$ for the underlying isometry, $K=L^\nu$, $r=\operatorname{rank}K=48-2m$, and $Q(x)=(x,x)/2$. Each primitive cube root occurs $m$ times. In the standard lift description the shift is $s/3$ with $s\in K$, since the lift has order dividing three and $L$ is unimodular. A torus factor off the fixed space can be removed by conjugation since $1-\nu$ is invertible there.

The fixed lattice is primitive. Orthogonal projection maps $L$ onto $K^*$ by unimodularity and extension of integral functionals. Thus $3K^*\subset K$ by the norm operator $1+\nu+\nu^2$. Write $\det K=3^a$. The radical of $K/3K$ has dimension $a$, being $3K^*/3K$. The orthogonal complement lattice has the same determinant by unimodular gluing. Its dual projects from $L$ as well, and $1-\nu$ maps that dual into the complement lattice. Its determinant there is $3^m$, so $a\le m$.

For reference the twisted momenta, vacuum energy before momentum, and common multiplicity factor are
\[
 K^*-s/3,\qquad m/9,\qquad 3^{(m-a)/2}.
\]
The inverse sector has the opposite shift. For the momentum convention and vacuum energy see \cite[Section 3.1]{MS}. The multiplicity follows from the character transform below. For a check, the twining series has numerator $\sum_{x\in K}e((s,x)/3)q^{Q(x)}$ and denominator $\eta(\tau)^{r-m}\eta(3\tau)^m$. Poisson and eta inversion give the shifted theta series divided by $\eta(\tau)^{r-m}\eta(\tau/3)^m$ with exactly the displayed factor. In particular $m-a$ is even, also forced by integrality of the first nonzero coefficient. The energy shift follows by adding two to the leading exponent before momentum. Type zero implies
\[
 m+Q(s)\equiv0\pmod3,
\]
by considering the momentum $-s/3$.

Put $U=V/\!/\langle g\rangle$. If there is $u\in K$ with $(u,s)=0\bmod3$ and $Q(u)\ne0\bmod3$, its zero mode on $U$ is integral by the momentum formula. The current identity gives $3\mid b(U)$. The order-three residue formula gives $3\mid\dim(V_2)^g$ since $3\mid b(V)$.

Otherwise the orthogonal complement of the image of $s$ in the nonsingular quotient of $K/3K$ is totally isotropic. Its dimension is at least $r-a-1$, so $r-a\le2$. Since $a\le m$, this implies $m\ge16$. At $m=16$ the type condition gives $Q(s)\ne0\bmod3$. The orthogonal complement is then nonsingular as well as totally isotropic, so $r-a=1$. This contradicts evenness of $m-a$ at $r=m=16$. Thus $m\ge17$, $r\le14$, and $m-a\ge4$ by parity.

\subsection{A mixed second moment}
We prove the extra factor of three needed in this remaining case. Reduce $L$ modulo three, with its nonsingular pairing, and write $D=\nu-1$. Then $D^3=0$ and $D^2=1+\nu+\nu^2$ in characteristic three. The image of $D^2$ lies in the image of $K$ modulo three. The fixed space $\ker D$ has dimension at least 16 by the Jordan block sizes. Since $r\le14$, choose $y\in\ker D$ outside the image of $K$. Choose $z$ orthogonal to that image with $(y,z)\ne0$ modulo three. Lift both to $L$.

The mixed trace $\Tr_{V_2}y_0z_0$ is zero modulo three. Indeed group the momentum summands by $\nu$-orbits. Oscillator multiplicities are constant on each orbit, fixed momenta pair trivially with $z$ modulo three, and every orbit of length three contributes a multiple of
\[
 (y,x)(z,(1+\nu+\nu^2)x)=0\pmod3 .
\]
The lifts need only be fixed or orthogonal after reduction. Applying the polarized current identity now gives
\[
 b(V)\equiv24(d_V+3)\pmod9.
\]

Let $u_1=\Tr(g|V_1)$ and $t=\Tr(g|V_2)$. There are no twisted poles since $m/9>5/3$ and weights lie in $\frac13\Z$. The twisted constant $B$ is divisible by nine by the multiplicity factor. The same weight-two residue as in the preceding section, now retaining the two untwisted polar terms, gives
\[
 B=t+12(u_1+3).
\]
Since $u_1\equiv d_V\bmod3$ by self-duality,
\[
 3\dim(V_2)^g=b(V)+2t\equiv24(d_V-u_1)\equiv0\pmod9.
\]
This proves Theorem~\ref{latthree}. The congruence modulo nine before division is essential.

\subsection{What survives along mixed chains}
Every chain beginning with such an order-three step and continuing with arbitrary orders prime to three misses an extremal target. The same holds if a chain can be reordered to this form with the same final character. For example, suppose a cyclic gauging of order $3n$, $3\nmid n$, factors as compatible successive gaugings of its two coprime factors. Summing the commuting-pair formula first over the two coordinates in the order-three factor gives this order of gauging. This argument requires compatible lifts and intermediate orbifolds.

More generally, for a chain of cyclic prime-order steps from a lattice theory, with orders $p_i$ and fixed dimensions $a_i$ at the steps of order three, there is an exact formula
\[
 b_{\rm end}\equiv\sum_{i:p_i=3} a_i\prod_{j>i}\epsilon_j\pmod3,\qquad
 \epsilon_j=-1\ (p_j=3),\quad \epsilon_j=p_j^{-1}\ (p_j\ne3)
\]
in $\mathbb F_3$. This follows by iterating the preceding section. Thus the first step leaving residue zero cannot be an order-three step on a lattice source of the indicated kind. Nor can it occur in a segment that can be reordered back to such a step followed by orders prime to three. An extremal target requires the displayed sum to equal one and an even step somewhere in the chain.

For arbitrary group orders there is a related exact accounting device. At $\rho$ write $A_i=Z_{V_i}(\rho)$ and $C_i$ for the sum at that point over nonidentity commuting pairs of step $i$. If the orders are $N_i$ and $M=\prod_iN_i$, then
\[
 M A_{\rm end}=A_0+\sum_i C_i\prod_{j<i}N_j.
\]
Here $C_i$ is an integer by the orbifold formula. When $3^e$ exactly divides $M$, the right side must be congruent to $M$ modulo $3^{e+1}$ for an extremal target. Reduction only modulo three loses the necessary information.

\subsection{A Sylow reduction for a single mixed group}
There is a further extension without a global factorization of the gauging. Suppose $|G|=3n$, $3\nmid n$, and $P=\langle p\rangle$ has order three. Assume conjugation invariance of the pair functions, exact covariance as above and ordinary compatible centralizer lifts on twisted sectors. Assume the $P$ orbifold of the lattice source satisfies Theorem~\ref{latthree}. Exclude for the moment the following configuration. A commuting pair $(x,y)$ outside $C_G(P)^2$ satisfies
\[
 (pxp^{-1},pyp^{-1})=R^{\pm1}(x,y),\qquad R(x,y)=(x^{-1}y,x^{-1}).
\]
Then $3\mid b(V/\!/G)$.

Indeed conjugation by $p$ and $R$ commute and generate an action of $C_3\times C_3$. Off the centralizer, orbits have size nine unless there is a diagonal stabilizer as displayed or $R$ fixes the pair. The latter pairs are $(x,x^{-1})$ with $x$ of order three outside the centralizer. Their number is $2(n_3-1)$ where $n_3$ is the number of Sylow three-subgroups, since the only order-three subgroup centralizing $P$ is $P$. All are conjugate to one of the two generator pairs from $P$, whose values agree by $-I$. To justify a factor nine one needs more than $3\mid n_3-1$. The common value at $\rho$ is divisible by three in the algebraic integers. In fact the $P$ numerator is divisible by nine since its orbifold constant is divisible by three. The identity term is divisible by three and the other six pairs form triples. Subtraction leaves twice the common value divisible by three, proving the assertion.

On $C_G(P)$ the Schur--Zassenhaus theorem gives $C_G(P)=P\times H$ with $3\nmid|H|$, since $P$ is central there. For commuting $x,y\in H$ set
\[
 A_{x,y}=\frac13\sum_{i,j\bmod3}F_{p^ix,p^jy}.
\]
These functions have integral cyclotomic coefficients by averaging over $j$ on each twisted sector, which projects to the $P$-fixed space. They are permuted by modular transformations. Thus their values at $\rho$ are algebraic integers by the monic polynomial argument. All but $A_{1,1}$ occur in triples, and $A_{1,1}$ is the $P$ orbifold character. Multiplication by three shows the centralizer contribution is divisible by nine. This proves the claim after dividing by $|G|$ and using rational integrality.

For example the forbidden configuration cannot occur if every abelian subgroup of order prime to three is cyclic and all primes dividing $n$ are $2\bmod3$. Indeed the pair generates a $P$-stable abelian group. If it has a three-part, its unique subgroup of order three is normalized by $P$ and hence equals $P$. The pair would centralize $P$. Otherwise the cyclic group's automorphism group has order prime to three by the prime condition. In general the diagonal orbits of size three are a genuine outstanding term. This reduction does not dispose of them.

\subsection{A limitation of genus-one congruences}
There is a useful adversarial test at the level of modular functions. Set $t_3=(\eta(\tau)/\eta(3\tau))^{12}$ and $J=j-744$. Take the formal source $Z=J^2-393768+1$ and $F=t_3^2+24t_3+37$. Both start $q^{-2}+1+O(q)$. At zero $F$ becomes $37+24D+D^2$ with $D=729/t_3(\tau/3)$, so the twisted constant is 37. The formal orbifold has constant $1+2\cdot37=75$ and fixed dimension one. Reversing this pair gives source constant 75 and target constant one. More explicitly the dual trace is $(Z+2F)/3$ minus the integral-weight part of the twisted series. Its constant is $-36$, and $(75-72)/3=1$. 
In fact the nine sector characters of this formal example have nonnegative integral coefficients at every grade. The three untwisted projections are $(Z+2F)/3$ and two copies of $(Z-F)/3$. Reduction modulo three gives $F\equiv Z$ since $\prod(1-q^{3n})\equiv\prod(1-q^n)^3$, $E_4\equiv1$ and the constant of $Z$ is one. More precisely the additive constant in $J^2-393768+1$ is one modulo three. For the magnitude bound put $P=\prod(1-q^n)^{-1}$. At degree $n\ge3$ the absolute coefficient of $q^2F$ is bounded by
\[
 [q^n]P^{24}+24[q^{n-1}]P^{12}.
\]
This follows by replacing each $(1-q^j)/(1-q^{3j})$ by the coefficientwise absolute majorant $(1+q^j)/(1-q^{3j})$, which is bounded by $(1-q^j)^{-1}$. Meanwhile $[q^n]q^2Z$ is at least twice $[q^n]qJ$ by positivity, hence at least twice
\[
 [q^n]P^{24}+720[q^{n-1}]P^{24}.
\]
This proves both inequalities, and the initial terms agree. The twisted projections simply separate the three exponent classes of the positive expansion at zero, with the inverse twist interchanging the charge labels. The modular laws follow by taking the orbit of $F$ on $\Gamma_0(3)\backslash SL_2(\Z)$ and labeling nonzero pairs up to sign. Swapping twist and charge labels on the projected characters preserves the modular matrices. Indeed $T$ acts by $e(ij/3)$ and the Fourier kernel of $S$ is $e(-(il+jk)/3)/3$ from $(i,j)$ to $(k,l)$, as follows by Fourier inversion. Thus the reversed example also passes these tests.

This does not assert positivity after removing all descendants, the existence of intertwining operators, or a vertex algebra construction. It rules out a proof using only these genus-one modular laws and nonnegative integral state counts. For a nonlattice intermediate theory the mixed moment proof has no given momentum decomposition. For example, direct enumeration gives six exceptional diagonal pairs for each chosen Sylow generator in $A_4$ and $S_4$, and none in $S_3$. The program \texttt{verify\_order\_three.py} checks the rank alternatives, residue arithmetic, group orbit examples and finite expansions of this pair.

\subsection{Two formal mixed chains}
The same example can be extended to both $72\to75\to1$ and $48\to75\to1$. To specify the direction, write $Z_b=J^2+b-393768$. Start at $Z_{75}$ and put $t_2=(\eta(\tau)/\eta(2\tau))^{24}$. The order-two twining functions are
\[
 F_C=t_2^2+48t_2+C,\qquad C=31,\ 15.
\]
Their constants are $C-24$, and the twisted expansions have constant $C$ and no poles, by eta inversion. Thus the projected invariant constants are $41,33$, respectively. Adding the integral twisted states gives $72,48$. The resulting invariant partition functions are determined by their common polar part and these constants. Reversing the order-two edge by exchanging twist and charge labels gives the indicated chains. The forward and reverse traces need not coincide.

For completeness, positivity here holds at all levels. Reduction modulo two gives $Z_{75}\equiv F_C$ since $(1-q^m)^2\equiv1-q^{2m}$ and $C$ is odd. Write $A=P^{24}$, with $P$ as above. Then $q^2 F_C$ is bounded coefficientwise in absolute value by $A^2+48q A+Cq^2$, using $(1-q^m)/(1-q^{2m})=(1+q^m)^{-1}$. Also $qJ$ dominates $A-24q+720q(A-1)$ coefficientwise, with both summands nonnegative. For $n\ge3$ the coefficient of $q^n$ in its square is at least
\[
 [q^n](A^2-48qA+1440q(A-1)(A-24q))\ge [q^n](A^2+48qA),
\]
since the constant of $A-24q$ is one. The first three coefficients are immediate. At the twisted cusp $t_2$ becomes $4096/t_2(\tau/2)$ with positive coefficients, so splitting by exponent parity preserves positivity. This establishes formal state counts only. No lift of one symmetry through the other step is supplied.
\section{Scope and verification}
The estimates fix the order before taking $k$ large. They give no order-uniform constant and no existence result. Even orders greater than two in the NS family remain untreated. The regular representation conclusion describes relative multiplicities, with no assertion of exact divisibility.
The accompanying Python program checks involution expansions, compares horizontal and transformed series for all anomalies at bosonic orders two through twelve and NS orders three, five, seven, nine and fifteen, and checks partition identities through size sixteen. It also tests the unit-cusp congruence through order eighteen and the divisor inequalities through order thirty. The finite decimal comparisons are regression tests at one imaginary argument. The proofs of the sector laws, cusp estimates and asymptotic bounds are independent of these tests.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.

\end{document}